\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=464pt,textheight=666pt,top=61pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{titlesec}
\titlespacing*{\section}{0pt}{2.5ex plus .5ex minus .2ex}{1.2ex plus .2ex}
\titlespacing*{\subsection}{0pt}{2ex plus .4ex minus .2ex}{1ex plus .2ex}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Optimal Ramsey exponents for odd cycles versus cliques},
  pdfauthor={Jie Ma, Dhruv Mubayi, and Fulin Yang}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{claim}[theorem]{Claim}
\newenvironment{claimproof}
  {\begin{proof}}
  {\end{proof}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cay}{Cay}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{17.28}{17.28}{10.95}{8}
\title{Optimal Ramsey exponents for odd cycles versus cliques}
\author{Jie Ma\thanks{School of Mathematical Sciences, University of Science
  and Technology of China, Hefei 230026, China, and Yau Mathematical Sciences
  Center, Tsinghua University, Beijing 100084, China.
  Email: \href{mailto:jiema@ustc.edu.cn}{\texttt{jiema@ustc.edu.cn}}.
  Supported by the National Key Research and Development Program of China
  (grant 2023YFA1010201) and the National Natural Science Foundation of
  China (grant 12125106).}%
  \qquad
  Dhruv Mubayi\thanks{Department of Mathematics, Statistics, and Computer Science,
  University of Illinois Chicago, Chicago, IL 60607, USA.
  Email: \href{mailto:mubayi@uic.edu}{\texttt{mubayi@uic.edu}}.}
  \qquad
  Fulin Yang\thanks{Qiuzhen College, Tsinghua University, Beijing 100084, China.
  Email: \href{mailto:yfl23@mails.tsinghua.edu.cn}{\texttt{yfl23@mails.tsinghua.edu.cn}}.}}
\date{}

\begin{document}

\maketitle
\vspace{-0.8em}

\begin{abstract}
For every fixed integer $k\ge 2$ and all sufficiently large $t$, we
give a strongly explicit construction of a graph on $t^{k/(k-1)-o(1)}$
vertices with no independent set of size $t$ and no odd cycle of length
at most $2k-1$. Starting with a Cayley graph, we recursively
enlarge it by combining restricted blow-ups. Together with the
known upper bound for the Ramsey
number of an odd cycle versus a clique, this gives
\[
   r(C_{2k-1},K_t)=t^{k/(k-1)+o(1)}
   \qquad\text{as }t\to\infty.
\]
For $k=2$, the resulting triangle-free graphs give a strongly explicit
lower bound of $t^{2-o(1)}$ for $r(3,t)$, improving the exponent $3/2$
in Alon's 1994 construction.
\end{abstract}

\section{Introduction}\label{sec:intro}

For a graph $G=(V(G),E(G))$, write $\alpha(G)$ and $\Delta(G)$ for its independence number and maximum
degree. Let $K_t$ be the complete graph on $t$ vertices and $C_\ell$
the cycle of length $\ell$. For a graph $F$, the Ramsey number
$r(F,K_t)$ is the least integer $n$ such that every $F$-free graph
$G$ on $n$ vertices satisfies $\alpha(G)\ge t$. In this paper, we study
$r(C_{2k-1},K_t)$ for a fixed integer $k\ge 2$ as $t\to\infty$.
Throughout, a subscript $k$ in asymptotic notation indicates dependence on $k$, and
all logarithms are natural unless a base is indicated.
For integers $n\ge 1$, write $[n]=\{1,\ldots,n\}$.

When $k=2$, this is the classical off-diagonal Ramsey number
$r(3,t)=r(K_3,K_t)$. The upper bound of Ajtai, Koml\'os and
Szemer\'edi~\cite{AKS} and the lower bound of Kim~\cite{Kim} together
give $r(3,t)=\Theta(t^2/\log t)$. For $k\ge 3$, Erd\H{o}s, Faudree,
Rousseau and Schelp~\cite{EFRS} proved in 1978 that
$r(C_{2k-1},K_t)=O_k(t^{k/(k-1)})$. The best known upper bound is
\begin{equation}\label{eq:known}
 r(C_{2k-1},K_t)=O_k\left(\frac{t^{k/(k-1)}}{(\log t)^{1/(k-1)}}\right).
\end{equation}
Caro, Li, Rousseau and Zhang~\cite[Theorem~5]{CLRZ} proved this for
$C_5$. Sudakov~\cite{Sudakov} and, independently, Li and
Zang~\cite{LiZang} obtained~\eqref{eq:known} for all $k\ge 3$.

For the lower bound, Spencer~\cite{Spencer} used the Lov\'asz local lemma to show that for every $k\ge 3$,
\(
 r(C_{2k-1},K_t)=\Omega_k\left(
       \left(t/\log t\right)^{1+1/(2k-3)}\right).
\)
Bohman and Keevash~\cite{BK} improved the logarithmic factor using the
$C_{2k-1}$-free process. Mubayi and Verstra\"ete~\cite{MV} improved it
further by sampling vertices of the pseudorandom graphs of Alon and
Kahale~\cite{AK}. By a different construction, Mubayi and
Verstra\"ete also raised the exponent of $t$ to $11/8$ for $C_5$ and
$11/9$ for $C_7$. Using the incidence graphs of generalized hexagons
and octagons, Conlon, Mattheus, Mubayi and Verstra\"ete~\cite{CMMV}
further improved these bounds to
\[
  r(C_5,K_t)\ge t^{10/7-o(1)}
  \qquad\text{and}\qquad
  r(C_7,K_t)\ge t^{5/4-o(1)}.
\]
Recently, Campos, Jenssen, Michelen, Pfender and
Sahasrabudhe~\cite{CJMPS} obtained the first polynomial improvement
on Spencer's bound for every $k\ge 5$. By superimposing two blow-ups
of random graphs, they proved that
\[
  r(C_{2k-1},K_t)\ge t^{1+2/(4k-7)-o(1)}.
\]
Conlon, Mattheus, Mubayi and Verstra\"ete~\cite{CMMV} suggested that
the exponent $k/(k-1)$ in~\eqref{eq:known} is best possible.
They further showed that this would follow from their conjecture on
the maximum number of edges in biregular bipartite graphs of girth
at least $4k$.

We confirm their prediction. In fact, our graphs contain no odd
cycle of length at most $2k-1$. The \emph{odd girth} of a graph is
the length of a shortest odd cycle, or infinity if it is bipartite.
We call a sequence of graphs $\{G_t\}_t$ with $V(G_t)=[n_t]$
\emph{strongly explicit} if a deterministic algorithm computes $n_t$
from $t$ in $(\log t)^{O_k(1)}$ bit operations and, given $t$ and
any pair $u,v\in[n_t]$, decides whether $uv\in E(G_t)$ in
$(\log t)^{O_k(1)}$ bit operations per pair, including all preprocessing.

\begin{theorem}\label{thm:ramsey}
For every fixed integer $k\ge 2$, there is a strongly explicit sequence
of graphs $\{G_t\}_t$ such that, for all sufficiently large $t$, $G_t$
has odd girth at least $2k+1$, $\alpha(G_t)<t$ and
\[
 |V(G_t)|\ge t^{k/(k-1)}
 \exp\!\left(-O_k\bigl((\log t)^{2/3}(\log\log t)^{1/3}\bigr)\right).
\]
In particular, $r(C_{2k-1},K_t)=t^{k/(k-1)+o(1)}$ as $t\to\infty$.
\end{theorem}

Thus $r(C_5,K_t)=t^{3/2+o(1)}$ and $r(C_7,K_t)=t^{4/3+o(1)}$.
The case $k=2$ deserves special mention. In 1994, Alon~\cite{Alon}
gave an explicit construction of triangle-free graphs on $n$ vertices
with independence number $O(n^{2/3})$, yielding the explicit lower
bound $r(3,t)=\Omega(t^{3/2})$. The exponent $3/2$ remained the best
known for explicit constructions (see, e.g.,~\cite{IM}).
Theorem~\ref{thm:ramsey} gives a strongly explicit lower bound of
$t^{2-o(1)}$ for $r(3,t)$. It remains open to attain the order
$t^2/\log t$ explicitly.

Theorem~\ref{thm:ramsey} follows from the next result.
To obtain the exponent $k/(k-1)$, we construct graphs of every
sufficiently large order $n$ with independence number at most
$n^{(k-1)/k+o(1)}$.

\begin{theorem}\label{thm:graph}
For every fixed integer $k\ge 2$ and all sufficiently large $n$, there
is a graph $G$ on $[n]$ of odd girth at least $2k+1$ such that
\[
 \Delta(G)\le n^{1/k}
 \qquad\text{and}\qquad
 \alpha(G)\le n^{1-1/k}
   \exp\!\left(O_k\bigl((\log n)^{2/3}(\log\log n)^{1/3}\bigr)\right).\footnote{For infinitely many $n$, the graph $G$ is a connected Cayley graph of a group of nilpotency class two. We refer to Section~\ref{sub:notation} for the group-theoretic terminology.}
\]
Given $n$ and any two vertices, a deterministic algorithm decides
whether they are adjacent in $(\log n)^{O_k(1)}$ bit operations,
including all preprocessing.
\end{theorem}

The greedy bound $\alpha(G)\ge n/(\Delta(G)+1)$ shows that neither
exponent in Theorem~\ref{thm:graph} can be decreased while the other
is fixed. For comparison, Alon and Kahale~\cite{AK} extended
Alon's construction to graphs of odd girth at least $2k+1$ with
$\alpha(G)=O_k(n^{1-1/(2k-1)})$ (also see~\cite{KS}).

\subsection{Notation and organization}\label{sub:notation}

For a graph $F$ and $X\subseteq V(F)$, write $F[X]$ for the subgraph
of $F$ induced by $X$.
For a finite group $\Gamma$ and an inverse-closed set
$S\subseteq\Gamma\setminus\{1\}$, we write $\Cay(\Gamma,S)$ for
the Cayley graph on $\Gamma$ in which two vertices $x,y$ are
adjacent if and only if $x^{-1}y\in S$. We call $S$ the
\emph{connection set}. A nonabelian group has \emph{nilpotency
class two} if every commutator $x^{-1}y^{-1}xy$ commutes with
every group element.

For a set $D$ and an integer $s\ge0$, let $D^s$ be the set of
$s$-tuples from $D$. We take $[0]=\varnothing$ and let $D^0$ consist
of the empty tuple.
For a prime power $q$, let $\F_q$ be the field of order $q$,
$\F_q^\times=\F_q\setminus\{0\}$ and $\F_q[X]$ the polynomial ring
in $X$ over $\F_q$. We write $x\cdot y$ for the usual dot product
and $\ker L$ and $\im L$ for the kernel and image of a linear map $L$.

We write $\mathbf 1_U$ for the indicator of $U$ and $\Pr$, $\E$
and $\Var$ for probability, expectation and variance. Subscripts
on $\Pr$ and $\E$ indicate the variable over which we average.

\medskip

Most of the paper (Sections~\ref{sec:outline}--\ref{sec:proof}) is
devoted to proving Theorem~\ref{thm:graph} for triangles.
Section~\ref{sec:outline} gives the recursive construction, an
equivalent explicit adjacency rule and an outline of the proof.
In Section~\ref{sec:extension}, we show that cancellation rules out
triangles and that a projection estimate bounds the independence
number (Proposition~\ref{prop:extension}).
Section~\ref{sec:group} establishes cancellation.
To verify the projection estimate, we bound the sizes of the sets
to be projected in Section~\ref{sec:aux} and construct the required
linear maps in Section~\ref{sec:maps}.
In Section~\ref{sec:proof}, we combine these results to establish
the properties of the graph defined in Section~\ref{sec:outline},
pass to graphs of prescribed order, and prove strong explicitness,
thereby completing the proof of Theorem~\ref{thm:graph} for triangles.
Finally, in Section~\ref{sec:odd}, we reduce cancellation for longer
odd cycles to the triangle case, thereby proving Theorem~\ref{thm:graph}
and hence \hyperlink{ramsey-proof}{Theorem~\ref*{thm:ramsey}}
for all $k\ge2$.

\section{The construction and an outline of the proof}\label{sec:outline}

Our construction is recursive. We illustrate it in the triangle case
of Theorem~\ref{thm:graph}, which already contains the main ideas.
Starting with a Cayley graph $H_0$, we construct $H_1,\ldots,H_m$
in turn. At stage $j$ we form $H_j$ by combining several families
of restricted blow-ups of $H_{j-1}$ on the same vertex set.
Edges of one family can destroy large independent sets in another,
but a triangle may use edges from several families.

We will show that the final graph $H_m$ is triangle-free and
satisfies $\alpha(H_m)\le N^{1/2+o(1)}$, where $N=|V(H_m)|$
(Proposition~\ref{prop:direct}). We first compare one stage of
the recursion with the construction of Hefty, Horn, King and
Pfender~\cite{HHKP}. We then give two equivalent definitions of the graphs
and explain how we exclude triangles and bound the independence
number.

\subsection{A comparison with Hefty, Horn, King and Pfender}\label{sub:hhkp}

Hefty, Horn, King and Pfender (HHKP)~\cite{HHKP} proved
$r(3,t)\ge(\tfrac12+o(1))t^2/\log t$ by combining two blow-ups.
In a \emph{blow-up} of a graph $F$, each vertex is replaced by an
independent set, called its \emph{class}, and each edge by a complete
bipartite graph between the corresponding classes.

HHKP choose independent random graphs $F_R$ on $V_R$ and $F_B$ on
$V_B$. The key is to use the two natural partitions of the grid
$V_R\times V_B$, one into rows and the other into columns. With the
rows as classes, we obtain a red blow-up of $F_R$ by joining every
cell in row $r$ to every cell in row $r'$ whenever $rr'\in E(F_R)$.
Similarly, the columns serve as the classes of a blue blow-up of
$F_B$. A pair of cells may receive both colors.

Independently of the two graphs, HHKP place the vertices of a given
set $V$ in distinct cells by choosing a uniformly random injection
$\iota=(\iota_R,\iota_B)\colon V\to V_R\times V_B$.
The row $\iota_R(v)$ and column $\iota_B(v)$ of each vertex $v$
determine its red and blue classes in $V$. Before any edges are
deleted, the graph on $V$ is the subgraph of the union of the two
blow-ups induced by the occupied cells.

Consider the occupied cells in a single row. They are independent
in red, but in blue they induce a copy of $F_B$ restricted to the
columns they occupy. More generally, a set $X\subseteq V$ is independent
in the union precisely when $\iota_R(X)$ is independent in $F_R$
and $\iota_B(X)$ is independent in $F_B$. In this sense,
\emph{each blow-up destroys the large independent sets arising from
the other blow-up}.

For fixed $F_R$ and $F_B$, consider all rectangles $I_R\times I_B$
with $I_R$ independent in $F_R$ and $I_B$ independent in $F_B$.
The random injection determines how many cells of each rectangle
are occupied. The largest of these counts is precisely the
independence number before edge deletion.

HHKP then delete edges to eliminate triangles and show that the
resulting graph still has small independence number. Campos
et~al.~\cite{CJMPS} adapted this idea to longer odd cycles.

In our construction the assignment to classes is algebraic, and
each stage uses the graph from the preceding stage
(Table~\ref{tab:hhkp}). Let $q$ be a prime power and fix a stage
$j\in[m]$. We form $H_j$ as the union
of $q$ spanning subgraphs $J_a$, one for each $a\in\F_q$. Apart
from a restriction on the edges, each $J_a$ is a disjoint union
of blow-ups of $H_{j-1}$. Its classes give the partition indexed
by $a$.

\begin{table}[!ht]
\centering
\small
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
 & \textbf{HHKP}~\cite{HHKP} & \textbf{Our construction} \\
\midrule
Initial graphs & Two independent random graphs & One explicit Cayley graph \\
Partitions into classes per stage & $2$ & $q$ \\
Blow-ups & Ordinary & Restricted \\
Assignment to classes & Random injection into $V_R\times V_B$ & Cosets and linear maps \\
Cycles excluded & Triangles & Odd cycles of length $\le 2k-1$ \\
How they are excluded & Edge deletion & Group-theoretic cancellation \\
Number of blow-up stages & One & $m$ \\
\bottomrule
\end{tabular*}
\caption{The two constructions. In Sections~\ref{sec:outline}--\ref{sec:proof} we take $k=2$.}
\label{tab:hhkp}
\end{table}

Two partitions would not suffice in our construction. For distinct
$a,b\in\F_q$, the graphs $J_a$ and $J_b$ admit a common projection
onto $H_{j-1}$ that preserves adjacency and has fibers of equal
size (Section~\ref{sub:cycles}). Thus every independent set of
$H_{j-1}$ lifts to one of the same density in $J_a\cup J_b$.
By averaging over $a\in\F_q$, we show that every independent set
$X$ in $H_j$ meets at least $|X|/2$ classes of some $J_a$
(Claim~\ref{cl:images}).

A triangle could now have one edge in each of $J_a$, $J_b$ and
$J_c$ for distinct $a,b,c\in\F_q$. To rule this out, we use
\emph{restricted blow-ups}, keeping only certain edges between
classes corresponding to adjacent vertices of $H_{j-1}$
(Section~\ref{sub:cycles}). An independent set may then meet both
classes, so we need a substitute for the rectangle argument
(Section~\ref{sub:bounding}).

\subsection{The recursive construction and the explicit adjacency rule}\label{sub:construction}

The recursive definition describes how the $q$ partitions enter
the construction of $H_j$ from $H_{j-1}$. The explicit rule lets
us test adjacency in $H_j$ without constructing the intermediate
graphs. We choose all parameters once, in terms of $m$.

Let $p=5$ and let $m$ be a sufficiently large power of $p$.
Take $h$ to be the least power of two at least $64m^2$ and put
\[
 q=m^{48},\qquad Q=q^h,\qquad W=\F_q^{m^2},\qquad Z=\F_q^{6m},
 \qquad Y=\F_Q^4 .
\]
Write $M=|W|$ and view $Y$ as a vector space over $\F_q$.
We use the symmetric bilinear map $B:W\times W\to Z$ in~\eqref{eq:forms}
and the linear maps $L_a:W\to Y$ in~\eqref{eq:solve} for $a\in\F_q$
(see Lemma~\ref{lem:maps}), all over $\F_q$.
The set of \emph{allowed differences} is
\[
 A=\{0\}\cup\{d\in W:B(d,d)\ne0\}.
\]
Let $\Tr:\F_Q\to\F_p$ be the absolute trace, given by
$\Tr(z)=\sum_{i=0}^{\log_p Q-1}z^{p^i}$. Our initial graph is
$H=\Cay(Y,S)$, where
\begin{equation}\label{eq:seed}
 S=\{\lambda(\tau,\tau^2,\tau^3,\tau^4):
       \tau\in\F_Q^\times,\ \lambda\in\F_Q,\ \Tr(\lambda)\in\{1,-1\}\}.
\end{equation}

\par\smallskip
\begingroup
\setlength{\fboxsep}{10pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{definition}[Recursive construction]\label{def:recursive}
Set $H_0=H$. For $j=1,\ldots,m$, construct $H_j$ from $H_{j-1}$
on the vertex set $V(H_j)=(W\times W\times Z)^j\times Y$.
Write a vertex as $x=(w,(u,v,z),y)$, where $(w,y)\in V(H_{j-1})$
and $(u,v,z)$ is the new \emph{triple}. Here $w$ lists the first $j-1$
triples and is empty when $j=1$.

\smallskip
For each \emph{type} $a\in\F_q$, construct a graph $J_a$ on $V(H_j)$
as follows.
\begin{enumerate}
\setlength{\itemsep}{3pt}
\setlength{\parsep}{0pt}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\item \emph{Partition} the vertices according to the pair $(c,e)$ given by
\[
 c=v-au,\qquad e=z+B(c,u).
\]
\item \emph{Project} each part onto $V(H_{j-1})$ by
$\psi_a(x)=(w,y+L_a u)$. In the part $(c,e)$, the \emph{class}
of $(w,\tilde y)$ consists of its $M$ preimages
\[
 \bigl(w,(u,au+c,e-B(c,u)),\,\tilde y-L_a u\bigr)
 \qquad (u\in W).
\]
\item \emph{Join} $x$ and $x'=(w',(u',v',z'),y')$ in $J_a$ if and
only if they lie in the same part, their images under $\psi_a$ are
adjacent in $H_{j-1}$ and $u'-u\in A$.
\end{enumerate}
Finally, take the union $H_j=\bigcup_{a\in\F_q} J_a$.
\end{definition}
\end{minipage}%
}
\par\endgroup
\medskip

Thus each $J_a$ consists of $M|Z|$ disjoint restricted blow-ups
of $H_{j-1}$, one for each $(c,e)\in W\times Z$.

\medskip

We can also
describe adjacency in $H_j$ using all $j$ triples at once.

\par\smallskip
\begingroup
\setlength{\fboxsep}{10pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\begin{definition}[Explicit adjacency rule]\label{def:direct}
For $0\le j\le m$, the neighbors of
$x=((u_i,v_i,z_i)_{i=1}^j,y)$ in $H_j$ are all vertices
$x'=((u_i',v_i',z_i')_{i=1}^j,y')$ obtained by choosing
$\xi\in S$ and, for each $i\in[j]$, a type $a_i\in\F_q$ and an
allowed difference $d_i\in A$, and setting
\begin{equation}\label{eq:direct}
 \begin{aligned}
 (u_i',v_i',z_i')&=\bigl(u_i+d_i,\,v_i+a_i d_i,\,
              z_i+B(a_i u_i-v_i,d_i)\bigr) \qquad (i\in[j]),\\[2pt]
 y'&=y+\xi-\sum_{i=1}^j L_{a_i}d_i .
 \end{aligned}
\end{equation}
\end{definition}
\end{minipage}%
}
\par\endgroup
\medskip

For $j=0$ the sum is empty and~\eqref{eq:direct} gives $H_0=H$.
Each stage $i$ contributes the correction $-L_{a_i}d_i$ to the step
$\xi$ in $H$. To verify the equivalence, fix $j\ge1$ and $a_j=a$.
Write $d_j=u_j'-u_j$ and $c=v_j-au_j$. The vertices lie in the
same part precisely when
\[
 v_j'-v_j=ad_j,\qquad
 z_j'-z_j=-B(c,d_j)=B(au_j-v_j,d_j).
\]
These are the conditions in the first line of~\eqref{eq:direct}
for $i=j$. If $d_j\in A$, adjacency in $J_a$ now reduces to
adjacency of the two images under $\psi_a$. This removes the last
triple and changes the difference $y'-y$ to $y'-y+L_a d_j$.
Repeating the test down to $H_0$ gives the first line for each $i$
with $d_i\in A$ and leaves the condition
$y'-y+\sum_{i=1}^j L_{a_i}d_i\in S$, precisely the second line.

Fixing the last $m-j$ triples of $H_m$ to zero gives an induced
copy of $H_j$, since the corresponding differences are zero.
In Section~\ref{sec:proof}, \hyperlink{order-fields}{Step~3}
specifies the fields and maps and \hyperlink{order-query}{Step~4}
gives the adjacency test for any given pair.

\begin{proposition}\label{prop:direct}
With these choices of $B$ and $L_a$, $H_m$ is a connected
triangle-free graph of order $N=(M^2|Z|)^m Q^4=M^{(2+o(1))m}$ with
\[
 \Delta(H_m)\le\sqrt N,\qquad
 \frac{\alpha(H_m)}{N}\le\left(\frac2M\right)^m .
\]
\end{proposition}

Thus $\alpha(H_m)\le N^{1/2+o(1)}$. Counting the choices
in~\eqref{eq:direct} gives $\Delta(H_m)\le(qM)^m|S|\le\sqrt N$,
since $q\le\sqrt{|Z|}$ and $|S|\le Q^2$.  We will prove Proposition~\ref{prop:direct}
in Section~\ref{sec:proof}.

\subsection{Why the graph is triangle-free}\label{sub:cycles}

We show that each stage preserves triangle-freeness. The initial
graph $H_0$ is triangle-free by Section~\ref{sub:trace}. Suppose
$H_{j-1}$ is triangle-free and consider a possible triangle in $H_j$.
For a step from $(w,(u,v,z),y)$ to $(w',(u',v',z'),y')$, write
$a=a_j$ and $d=u'-u$ for the type and difference in the last triple.

For two distinct types $a,b$, the graphs $J_a$ and $J_b$ admit
a common projection onto $H_{j-1}$. Indeed, the subspaces
$\{(d,ad):d\in W\}$ and $\{(d,bd):d\in W\}$ are complementary in
$W^2$. Hence there is a linear map $L:W^2\to Y$ with
$L(d,ad)=L_a d$ and $L(d,bd)=L_b d$. The map
\[
 (w,(u,v,z),y)\longmapsto (w,y+L(u,v))
\]
sends every edge of $J_a\cup J_b$ to an edge of $H_{j-1}$.
Indeed, for a step of type $a$ the change in $L(u,v)$ is $L_a d$,
which cancels the last correction in~\eqref{eq:direct}, and
similarly for $b$. All fibers have size $M^2|Z|$, explaining why
two types alone would allow independent sets to lift without loss
of density.

A triangle using at most two types would therefore project to a
triangle in $H_{j-1}$. By~\eqref{eq:direct}, an edge
with $d=0$ belongs to every $J_a$. It remains to exclude three
distinct types with nonzero differences.

\emph{Our first idea} is to record the order of the steps in $z$.
Write $a_s,d_s$ for the type and difference in the last triple
on the $s$th step around the triangle.
If $u,v$ return to their starting values then
$\sum_s d_s=\sum_s a_s d_s=0$. Expanding~\eqref{eq:direct}, we see
that the total change in $z$ is
\[
 \sum_{1\le s<r\le3}(a_r-a_s)B(d_s,d_r)=(a_2-a_1)B(d_1,d_2),
\]
since the two terms involving $d_3$ cancel. The two relations also
force $d_2$ to be a nonzero multiple of $d_1$. Since $d_1$ is a
nonzero allowed difference, $B(d_1,d_1)\ne0$. Hence $z$ cannot
return to its starting value (Lemma~\ref{lem:group}).
The cost of this extra coordinate is only $|Z|=M^{o(1)}$.

\subsection{Bounding the independence number}\label{sub:bounding}

We follow the recursion backwards, from $H_m$ to $H_0$. At each
stage we project from $H_j$ to $H_{j-1}$, gaining one factor $2/M$
in the bound on the independence ratio in
Proposition~\ref{prop:direct}.

Recall that each $J_a$ in Definition~\ref{def:recursive} consists
of $M|Z|$ disjoint restricted blow-ups of $H_{j-1}$. In a single
blow-up we could take all $M$ copies of each vertex of an independent
set of $H_{j-1}$. For an independent set $X$ in $H_j$, however,
we can choose $a$ so that $X$ meets at least $|X|/2$ classes of $J_a$
(Claim~\ref{cl:images}). Some part then contains at least
$|X|/(2M|Z|)$ such classes, each giving a distinct vertex of
$H_{j-1}$ under $\psi_a$.

The difficulty is that these vertices need not be independent,
so we cannot immediately repeat the argument. \emph{Our second idea}
is to choose a representative of each occupied class in this part
and label its image by its index $u$. Adjacent
images must have labels differing by an element outside $A$, since
their representatives are nonadjacent.

At the next projection, keep the old labels of the representatives
and append their new indices. If two images are adjacent, either the
new indices differ by an element outside $A$ or the representatives
were already adjacent. In the latter case one of the old coordinates
witnesses a difference outside $A$. Thus the same rule holds after
each projection (Claim~\ref{cl:admissible}).

Call such a labeling \emph{admissible} and write $\beta_s(F)$ for
the largest size of a set of vertices of $F$ admitting one with
$s$ coordinates (Definition~\ref{def:label}). Thus $\beta_0(F)=\alpha(F)$.

Start with an independent set $X_m$ in $H_m$ and give its vertices
empty labels. For $j=m,\ldots,1$, suppose we can choose a type for
which $X_j$ meets at least $|X_j|/2$ classes. One of the $M|Z|$ parts
contains at least $|X_j|/(2M|Z|)$ occupied classes. Let $X_{j-1}$ be
the set of their images. Since $|V(H_j)|=M^2|Z|\cdot|V(H_{j-1})|$,
\[
 \frac{|X_j|}{|V(H_j)|}\le\frac2M\,\frac{|X_{j-1}|}{|V(H_{j-1})|}.
\]
After $m$ projections we have an admissible labeling of $X_0\subseteq Y$
with $m$ coordinates. Hence
\[
 \frac{|X_m|}{|V(H_m)|}\le
 \left(\frac2M\right)^m\frac{\beta_m(H)}{|Y|}
 \le\left(\frac2M\right)^m.
\]

The last inequality uses only $\beta_m(H)\le |Y|$. We need a sharper
bound to justify the choice of a type at each projection.
Fix the first $j-1$ triples. Each of the $M^2|Z|$ choices for the
$j$th triple leaves a copy of $H$, in which $X_j$ has at most
$\beta_m(H)$ vertices, since we can pad its labels with zeros.
Thus we need the following estimate only for sets $E$ of at most
$M^2|Z|\beta_m(H)$ pairs $(u,y)$. On average over $a$, the pairs
must give at least $|E|/2$ distinct images $y+L_a u$.
Repeated pairs lie in different parts and can be counted with
multiplicity. Summing over the first $j-1$ triples then gives the
required type (Claim~\ref{cl:images}).

Counting vertices with each label separately gives only
$\beta_m(H)\le M^m\alpha(H)$, which is too weak. \emph{Our third idea}
is to use the bilinear forms that excluded triangles to fix one
label coordinate at a time.

Consider a complete bipartite graph in a set with an admissible
labeling in $s$ coordinates, where $1\le s\le m$. Some coordinate
gives a difference $d\notin A$ on at least a $1/m$ fraction of the
edges. For each such edge $B(d,d)=0$. If no value were frequent
on either side, subtracting these identities would give two large
subspaces orthogonal under all the forms, contrary to our choice
(Lemmas~\ref{lem:forms} and~\ref{lem:labels}).

The graph $H$ contains many such complete bipartite graphs along
lines in $Y$. Suppose a set with an admissible labeling in $s$
coordinates has more than $q^{1+10ms}Q^3$ vertices. By
Lemma~\ref{lem:variance} we can choose such a graph in the set so
that any coordinate value occurring on less
than a $q^{-10m}$ fraction of the set occurs on less than a $q^{-4m}$
fraction of each side. Lemma~\ref{lem:labels} therefore gives a
coordinate constant on at least a $q^{-10m}$ fraction of the set.
Keeping this fraction and omitting the coordinate leaves a set above
the threshold for $s-1$. At $s=0$ the same sampling argument finds
an edge, a contradiction.

This gives $\beta_m(H)\le q^{1+10m^2}Q^3$ (Proposition~\ref{prop:H}).
Consequently $M^2|Z|\beta_m(H)\le Q^{7/2}$. Lemma~\ref{lem:maps}
supplies maps satisfying the projection estimate up to this size.

\section{Restricted blow-ups in Cayley graphs}\label{sec:extension}

Proposition~\ref{prop:extension} gives a common argument for triangles
and longer odd cycles. It assumes cancellation~\eqref{eq:cancel} to
exclude short odd cycles and a projection estimate~\eqref{eq:average} to
bound the independence number. We verify these hypotheses for the
recursive construction of Definition~\ref{def:recursive} in
Sections~\ref{sec:group}--\ref{sec:maps}.

\subsection{A relaxation of independence}\label{sub:beta}

We introduce $\beta_s(F)$ to bound the size of the image of an
independent set after $s$ projections. One projection can already
create edges in the image. We record why the endpoints of each such
edge had nonadjacent preimages.

Let $F$ be a graph, $W$ a finite-dimensional vector space over
$\F_q$ and $A=-A\subseteq W$ a set of \emph{allowed differences}
containing $0$. In the \emph{restricted blow-up} of $F$, each vertex
$x$ is replaced by the class $\{(x,d):d\in W\}$. We join $(x,d)$ and
$(y,e)$ if and only if $xy\in E(F)$ and $d-e\in A$. Taking $A=W$
gives the ordinary $|W|$-fold blow-up.

Project an independent set in this blow-up onto $V(F)$ and choose
one preimage $(x,d)$ for each vertex $x$ in its image. Label $x$ by
$d$. If two images are adjacent in $F$, their labels must differ
by an element outside $A$. The next definition records what remains
true after several projections.

\begin{definition}\label{def:label}
Let $s\ge0$ be an integer. An \emph{admissible labeling} of
$X\subseteq V(F)$ assigns to each vertex $x\in X$ a label
$f(x)=(f_1(x),\ldots,f_s(x))\in W^s$ so that for every edge
$xy\in E(F[X])$,
\begin{equation}\label{eq:labels}
 f_i(x)-f_i(y)\notin A\qquad\text{for some }i\in[s].
\end{equation}
For fixed $W$ and $A$, let $\beta_s(F)$ be the maximum size of a set
$X$ admitting such a labeling.
\end{definition}

The coordinate $i$ may vary from edge to edge. Since $0\in A$,
vertices with the same label form an independent set. When $s=0$
the only label is the empty tuple, so $\beta_0(F)=\alpha(F)$.
When $A=\{0\}$, an admissible labeling is
simply a proper coloring of $F[X]$ with colors from $W^s$.

We use two simple observations. Appending a zero coordinate preserves
admissibility, so $\beta_s(F)\le\beta_{s+1}(F)$. Conversely, on a set
where one coordinate is constant, we may omit that coordinate since
$0\in A$. Thus, if $s\ge 1$ and $f=(f_1,\ldots,f_s)$ is admissible on
$X$, then
\begin{equation}\label{eq:class}
 |\{x\in X:f_i(x)=d\}|\le\beta_{s-1}(F)
 \qquad (i\in[s],\ d\in W).
\end{equation}
Projecting a set will add a coordinate to its labeling. In
Section~\ref{sec:aux} we will use~\eqref{eq:class} to remove one.

\subsection{Cancellation and projection}\label{sub:extension}

We now give a group-theoretic version of the recursion in
Definition~\ref{def:recursive}. Each stage adds a group coordinate
in place of a triple. For a fixed type $a$, the parts indexed by
$(c,e)$ become the parts indexed by cosets of a subgroup.

Let $\ell_0\ge3$ be an odd integer. We take $\ell_0=3$ for triangles
and $\ell_0=2k-1$ in Section~\ref{sec:odd}. For now let $H=\Cay(Y,S)$
be any Cayley graph of odd girth greater than $\ell_0$, where $Y$ is
a finite-dimensional vector space over $\F_q$ and
$\varnothing\ne S=-S\subseteq Y\setminus\{0\}$. Fix an integer $m\ge1$
and a finite group $\Gamma$. We write $W$ and $Y$ additively and
$\Gamma$ multiplicatively, with identity $1$.

Let $\pi:\Gamma\to W$ be a homomorphism. For a triple $g=(u,v,z)$
we will take $\pi(g)=u$. For each $a\in\F_q$ suppose there is a
homomorphism $\sigma_a:W\to\Gamma$ with $\pi(\sigma_a(d))=d$ for
every $d\in W$. A step of type $a$ and difference $d$ takes $g$
to $g\sigma_a(d)$. Let $D_a=\sigma_a(W)$ and let $\mathcal C_a$ be the set of left cosets
of $D_a$ in $\Gamma$. Since $\pi(g\sigma_a(d))=\pi(g)+d$, the map
$\pi$ sends each coset bijectively onto $W$.

Fix linear maps $L_a:W\to Y$ over $\F_q$ and set $H_0=H$.
At stage $j\in[m]$, write a vertex of $H_j$ as
$(w,g,y)\in\Gamma^{j-1}\times\Gamma\times Y$. For each type $a$
partition the vertices into the parts
$\Gamma^{j-1}\times C\times Y$, where $C\in\mathcal C_a$.
Within each part the map
\[
 (w,g,y)\longmapsto\bigl((w,y+L_a\pi(g)),\pi(g)\bigr)
\]
is a bijection onto $V(H_{j-1})\times W$. Use this bijection to
place a restricted blow-up of $H_{j-1}$ on the part, as in
Section~\ref{sub:beta}. The union over all parts gives $J_a$,
and the union of the $J_a$ gives $H_j$.

As in Definition~\ref{def:direct}, we can also describe all the
edges explicitly. Two vertices lie in the same part precisely when
their last group coordinates satisfy $g'=g\sigma_a(d)$ with
$d=\pi(g')-\pi(g)$. The edge condition is $d\in A$ together with
adjacency of the projected vertices in $H_{j-1}$. The projection
adds $L_a d$ to the difference of the $Y$-coordinates. Iterating
from $H_j$ down to $H_0$ shows that $H_j$ is the Cayley graph on
$\Gamma^j\times Y$ with connection set consisting of all elements
\begin{equation}\label{eq:step}
 \left(\sigma_{a_1}(d_1),\ldots,\sigma_{a_j}(d_j),
       \ \xi-\sum_{i=1}^j L_{a_i}d_i\right),
 \qquad a_i\in\F_q,\quad d_i\in A,\quad \xi\in S.
\end{equation}
Here $a_i$ is the type of the step in coordinate $i$. When $d_i=0$,
its choice has no effect. This set is closed under inverses and avoids
the identity, since $\sigma_{a_i}(d_i)=1$ forces $d_i=0$ and $0\notin S$.
Fixing the last $m-j$ group coordinates of $H_m$ to $1$ gives an
induced copy of $H_j$.

We impose two conditions. The first ensures that the corrections
cancel on short closed walks, even when the types vary. For
$1\le\ell\le\ell_0$, $a_r\in\F_q$ and $d_r\in A$ for $r\in[\ell]$,
we require
\begin{equation}\label{eq:cancel}
 \prod_{r=1}^{\ell}\sigma_{a_r}(d_r)=1
 \quad\Longrightarrow\quad
 \sum_{r:\,a_r=a}d_r=0\quad\text{for every }a\in\F_q.
\end{equation}
The second condition limits the number of points identified by
the projections. We require that for every $E\subseteq W\times Y$
of size at most
$|\Gamma|\beta_m(H)$,
\begin{equation}\label{eq:average}
 \frac1q\sum_{a\in\F_q}|\{y+L_a d:(d,y)\in E\}|\ge\frac{|E|}{2}.
\end{equation}
In Claim~\ref{cl:images} we will use~\eqref{eq:average} separately
for each fixed $w$ in $(w,g,y)$. Each choice of $g$ leaves a copy
of $H$, and a set with an admissible labeling in at most $m$
coordinates meets each copy in at most $\beta_m(H)$ vertices.
This explains the threshold $|\Gamma|\beta_m(H)$.

\begin{proposition}\label{prop:extension}
Suppose that~\eqref{eq:cancel} and~\eqref{eq:average} hold.
For $0\le j\le m$, the graph $H_j$ has odd girth greater than $\ell_0$ and
\[
 \Delta(H_j)\le(q|W|)^j |S|,\qquad
 \alpha(H_j)\le\beta_{m-j}(H_j)
 \le \left(\frac{2|\Gamma|}{|W|}\right)^j\beta_m(H).
\]
Moreover, $H_j$ is connected if $H$ is connected and the sets
$\sigma_a(A)$ together generate $\Gamma$.
\end{proposition}

\begin{proof}
Counting the choices in~\eqref{eq:step} gives the degree bound.
If $H$ is connected, the steps with every $d_i=0$ generate the factor
$Y$. We may then cancel the last coordinate of any step. Taking
only one $d_i$ nonzero generates each factor $\Gamma$ under the
stated assumption, proving connectivity.

Consider a closed walk of length $\ell\le\ell_0$ in $H_j$ and write
its steps as in~\eqref{eq:step}. In each group coordinate the product
of the steps is the identity. By~\eqref{eq:cancel} the differences
sum to zero for each type, so by linearity all corrections cancel.
Thus the $\ell$ elements $\xi\in S$ sum to zero and give a closed
walk in $H$. Its length is even since every odd closed walk contains
an odd cycle.

It remains to bound the independence number. Projecting within a
part from $H_j$ to $H_{j-1}$ trades one group coordinate for one
label coordinate. Thus if the labels have $s$ coordinates, the sum
$j+s$ stays fixed. For $1\le j\le m$ and $0\le s\le m-j$ we claim that
\begin{equation}\label{eq:recurrence}
 \beta_s(H_j)\le\frac{2|\Gamma|}{|W|}\,\beta_{s+1}(H_{j-1}).
\end{equation}
Let $X\subseteq V(H_j)$ have an admissible labeling $f:X\to W^s$.
For $a\in\F_q$ and $C\in\mathcal C_a$ let
\[
 X_{a,C}=\{(w,y+L_a\pi(g)):(w,g,y)\in X,\ g\in C\}
 \subseteq V(H_{j-1}).
\]
The next two claims give an upper bound on each $|X_{a,C}|$ and
a lower bound on their sum for a suitable choice of $a$.

\begin{claim}\label{cl:admissible}
For each $a\in\F_q$ and $C\in\mathcal C_a$, there is an admissible
labeling $X_{a,C}\to W^{s+1}$.
\end{claim}

\begin{claimproof}
For each $x\in X_{a,C}$ choose a preimage $v=(w,g,y)\in X$ with
$g\in C$ and label $x$ by $(f(v),\pi(g))$. Consider two adjacent
images. If the last coordinates of their labels differ by an element
outside $A$, then~\eqref{eq:labels} holds. Otherwise their chosen
preimages are adjacent in the restricted blow-up, so $f$ already
gives~\eqref{eq:labels}. The latter case is impossible when $s=0$.
\end{claimproof}

\begin{claim}\label{cl:images}
There exists $a\in\F_q$ such that
$\sum_{C\in\mathcal C_a}|X_{a,C}|\ge |X|/2$.
\end{claim}

\begin{claimproof}
Fix $w\in\Gamma^{j-1}$. Several vertices $(w,g,y)\in X$ may give
the same pair $(\pi(g),y)$. To count each pair with its multiplicity,
let $\mathcal E_i$ be the set of pairs that occur at least $i$ times.
For each $g$, the vertices $(w,g,y)$ with $y\in Y$ induce a copy
of $H$, since a step fixing all group coordinates has every $d_i=0$.
Hence
\[
 \sum_{i\ge1}|\mathcal E_i|
 =|\{(g,y):(w,g,y)\in X\}|
 \le |\Gamma|\beta_s(H)\le|\Gamma|\beta_m(H),
\]
so each $\mathcal E_i$ lies in the range of
hypothesis~\eqref{eq:average}.

For fixed $a$, if $z=y+L_a d$ for some $(d,y)\in\mathcal E_i$,
there are at least $i$ choices of $g$ with $(w,g,y)\in X$ and
$\pi(g)=d$. They lie in distinct cosets of $D_a$, since $\pi$ is
injective on each coset. Thus $(w,z)$ belongs to at least $i$ sets
$X_{a,C}$. Since the sets $\mathcal E_i$ are nested, so are their
images. Counting each $z$ with its multiplicity gives
\[
 \sum_{C\in\mathcal C_a}|\{z:(w,z)\in X_{a,C}\}|
 \ge\sum_{i\ge1}|\{y+L_a d:(d,y)\in\mathcal E_i\}|.
\]
By~\eqref{eq:average}, the average of the left-hand side over $a$ is
at least $\frac12\sum_i|\mathcal E_i|$. Summing over $w$ shows that
the average of $\sum_C|X_{a,C}|$ is at least $|X|/2$, as required.
\end{claimproof}

Choose $a$ as in Claim~\ref{cl:images}. By Claim~\ref{cl:admissible},
\[
 \frac{|X|}{2}\le\sum_{C\in\mathcal C_a}|X_{a,C}|
 \le\frac{|\Gamma|}{|W|}\,\beta_{s+1}(H_{j-1}).
\]
This proves~\eqref{eq:recurrence}. Starting with $s=m-j$ and iterating
$j$ times gives the desired bound, since $\beta_0(H_j)=\alpha(H_j)\le\beta_{m-j}(H_j)$
and $H_0=H$.
\end{proof}

\section{The bilinear forms and triangle-freeness}\label{sec:group}

We construct the bilinear map $B$ in~\eqref{eq:direct} and use it to
prove cancellation~\eqref{eq:cancel} for triangles (Lemma~\ref{lem:group}).
The choice of $B$ also matters for the independence bound. Every
difference $d$ outside $A$ satisfies $B(d,d)=0$. To exploit these
equations in Section~\ref{sub:labels}, we need $B$ to be nonzero
somewhere on the product of any two large subspaces
(Lemma~\ref{lem:forms}).

As in Section~\ref{sub:construction}, take $W=\F_q^{m^2}$ and
$Z=\F_q^{6m}$ and write $B(x,y)=(B_\nu(x,y))_{0\le\nu<6m}$.
The arguments in this section work over any field $\F_q$ of odd
characteristic $p$ with $q\ge m^{48}$ and $m$ sufficiently large.

\subsection{The bilinear forms}

We seek forms that cannot all vanish on the product of two
$3m$-dimensional subspaces. Each will be a dot product after mapping
$W$ into $\F_q^{4m}$.
If two subspaces have images of dimension greater than $2m$ under
the same map, their images cannot be orthogonal. We will arrange
that each large subspace has such an image under more than half the
maps. Linear independence of the forms will also give connectivity.

\begin{lemma}\label{lem:forms}
There are $6m$ linearly independent symmetric bilinear forms
$B_0,\ldots,B_{6m-1}$ on $W$ over $\F_q$ such that for any two
subspaces $U,U'\subseteq W$ of dimension at least $3m$, some $B_\nu$
is not identically zero on $U\times U'$.
\end{lemma}

\begin{proof}
We adapt the folded Wronskian argument of Guruswami and
Kopparty~\cite{GK} in the form given by Forbes and
Guruswami~\cite{FG}. We identify $W$ with the polynomials in
$\F_q[X]$ of degree less than $m^2$ via their coefficient vectors.
Since $\F_q^\times$ is cyclic of order $q-1>24m^2$, we can choose
$\gamma\in\F_q^\times$ of order greater than $24m^2$. For $0\le\nu<6m$
and $f,g\in W$ let
\begin{equation}\label{eq:forms}
  E_\nu f=\bigl(f(\gamma^{4m\nu+j})\bigr)_{0\le j<4m},
  \qquad B_\nu(f,g)=E_\nu f\cdot E_\nu g.
\end{equation}
For $1\le i\le 6m<m^2$,
\[
 B_\nu(1,X^i)=(\gamma^{4mi})^\nu\sum_{j=0}^{4m-1}\gamma^{ij}.
\]
The sum is $(\gamma^{4mi}-1)/(\gamma^i-1)\ne0$, and the elements
$\gamma^{4mi}$ are distinct for $1\le i\le6m$. With rows indexed by
$\nu$ and columns by $i$, we obtain a Vandermonde matrix with nonzero
column factors. Thus $B(1,\cdot)$ maps $W$ onto $Z$, proving linear
independence.

Fix a subspace $U$ of dimension at least $3m$. To bound the number
of indices $\nu$ with $\dim E_\nu U\le2m$, choose
$f_1,\ldots,f_{3m}\in U$ of distinct degrees by row reduction.
We test all intervals of $3m$ consecutive evaluations in a block
using the same determinant.
The polynomial
\[
   \Psi(X)=\det\bigl(f_i(\gamma^jX)\bigr)_{1\le i\le 3m,\,0\le j<3m}
\]
has degree less than $3m^3$ and is nonzero. Indeed, its leading
coefficient is the product of the leading coefficients of the $f_i$
times the Vandermonde determinant on the distinct $\gamma^{\deg f_i}$.

At $X=\gamma^{4m\nu+r}$, where $0\le r\le m$, row $i$ consists of
entries $r$ through $r+3m-1$ of $E_\nu f_i$, indexed from zero.
If $\dim E_\nu U\le 2m$, the matrix therefore has rank at most $2m$
at each of these $m+1$ points. At any such point $c$, invertible
row operations over $\F_q$ make at least $m$ rows vanish upon
evaluation. Factoring $X-c$ from each of these rows shows that
$(X-c)^m$ divides $\Psi(X)$. All the points are distinct as $\nu,r$ vary.
Thus each index with $\dim E_\nu U\le 2m$ accounts for at least
$m(m+1)$ roots counted with multiplicity. As $\deg\Psi<3m^3$,
there are fewer than $3m$ such indices.

Applying this bound to $U$ and $U'$ gives an index $\nu$ with
$\dim E_\nu U+\dim E_\nu U'>4m$. Thus the images cannot be orthogonal
in $\F_q^{4m}$, as desired.
\end{proof}

\subsection{The group law and cancellation}\label{sub:group}

To prove cancellation in Lemma~\ref{lem:group}, we realize a step
in a triple as multiplication in a group. The group law is suggested
by the change in $z$ in~\eqref{eq:direct}. When the
increment in $(u,v)$ is $(d,ad)$, this change is
$B(au-v,d)=B(u,ad)-B(v,d)$. Thus for arbitrary $x=(u,v)$ and
$x'=(u',v')$ in $W^2$ we put
\[
 \Omega(x,x')=B(u,v')-B(v,u').
\]

On $\Gamma=W^2\times Z$ define the product
\begin{equation}\label{eq:law}
 (x,z)(x',z')=(x+x',z+z'+\Omega(x,x')).
\end{equation}
Bilinearity gives
$\Omega(x,x')+\Omega(x+x',x'')=\Omega(x',x'')+\Omega(x,x'+x'')$,
which proves associativity. By symmetry of $B$, $\Omega(x,x)=0$.
Thus the identity is $(0,0)$ and $(x,z)^{-1}=(-x,-z)$.
The commutator of $(x,z)$ and $(x',z')$ is $(0,2\Omega(x,x'))$.
All commutators are central, and some are nontrivial since $p$ is
odd and $B\ne0$. Hence $\Gamma$ has nilpotency class two and
\begin{equation}\label{eq:gamma}
 |\Gamma|=M^2|Z|=q^{2m^2+6m}.
\end{equation}

For $a\in\F_q$ and $d\in W$ put
\[
 T_a d=(d,ad),\qquad \sigma_a(d)=(T_a d,0).
\]
Since $\Omega(T_a d,T_a d')=0$, each $\sigma_a$ is a homomorphism.
For the homomorphism $\pi$ of Section~\ref{sub:extension} take
$\pi((u,v),z)=u$. Right multiplication by $\sigma_a(d)$ now gives
exactly the first line of~\eqref{eq:direct}. As $d$ ranges over $W$,
the resulting coset consists of all triples with the same $v-au$ and
$z+B(v-au,u)$. Thus the cosets give precisely the parts in
Definition~\ref{def:recursive}, and the first component of the bijection
in Section~\ref{sub:extension} is $\psi_a$. Equivalently, the
connection set~\eqref{eq:step} gives the explicit adjacency
rule~\eqref{eq:direct} at every stage $j$.

\begin{lemma}\label{lem:group}
The maps $\sigma_a$ satisfy~\eqref{eq:cancel} for walks of length at
most three, and the sets $\sigma_a(A)$ together generate $\Gamma$.
\end{lemma}

\begin{proof}
For cancellation we use the two coordinates of the product in
\eqref{eq:law} in turn. Suppose a product of at most three factors
$\sigma_{a_i}(d_i)$ with $d_i\in A$ is the identity. Discard the
factors with $d_i=0$ and reindex the rest.
Writing $x_i=T_{a_i}d_i$, we obtain from~\eqref{eq:law}
\begin{equation}\label{eq:two}
 \sum_i x_i=0,\qquad \sum_{i<j}\Omega(x_i,x_j)=0.
\end{equation}
If at most two types occur, the first identity in~\eqref{eq:two} gives
\eqref{eq:cancel} by linear independence of $(1,a)$ and $(1,b)$
for distinct $a,b$.

Suppose three distinct types occur. Since $x_3=-x_1-x_2$,
the terms involving $x_3$ in the second identity sum to
$\Omega(x_1+x_2,x_3)=0$. The first identity gives
$(a_1-a_3)d_1+(a_2-a_3)d_2=0$, so $d_2=\lambda d_1$ for some
$\lambda\ne0$. The remaining term is
\begin{equation}\label{eq:triangle}
 \Omega(x_1,x_2)=(a_2-a_1)\lambda B(d_1,d_1)\ne0,
\end{equation}
a contradiction. This calculation will also exclude longer odd
cycles in Section~\ref{sub:compression}.

To prove generation, we first show that $A-A=W$. Choose $w\in W$ with
$B(w,w)\ne0$. Such a $w$ exists since $B\ne0$, $p$ is odd and
$2B(x,y)=B(x+y,x+y)-B(x,x)-B(y,y)$. For any $d\in W$, some coordinate of
$B(d+\lambda w,d+\lambda w)$ is quadratic in $\lambda$ with nonzero leading coefficient. As $q>3$,
we can choose $\lambda\ne0$ with $d+\lambda w,\lambda w\in A$.

Thus the subgroup generated by the $\sigma_a(A)$ contains every
$\sigma_a(W)$. It projects onto $W^2$ since $T_0(W)$ and $T_1(W)$
span $W^2$. The commutator of lifts of $(x,0)$ and $(0,y)$ is
$(0,2B(x,y))$. These commutators fill $\{0\}\times Z$ since
$B(1,\cdot)$ is onto by the proof of Lemma~\ref{lem:forms}.
This gives all of $\Gamma$.
\end{proof}

\section{Bounding \texorpdfstring{$\beta_m(H)$}{\unichar{946}\unichar{8344}(H)}}\label{sec:aux}

We prove Proposition~\ref{prop:H}, which for the graph $H$ in~\eqref{eq:seed} gives
\[
                 \beta_m(H)\le q^{1+10m^2}Q^3.
\]
In Proposition~\ref{prop:extension} the projection estimate~\eqref{eq:average}
is a hypothesis. We used it in Claim~\ref{cl:images} for sets of size
at most $|\Gamma|\beta_m(H)$. By~\eqref{eq:gamma}, our bound gives
$|\Gamma|\beta_m(H)\le Q^{7/2}$. In Section~\ref{sec:maps} we construct
maps satisfying~\eqref{eq:average} throughout this range.

Recall that $\beta_m(H)$ is the maximum size of a set with an
admissible labeling in $m$ coordinates. We argue by induction on the
number of coordinates. To remove one by~\eqref{eq:class}, we seek a
coordinate that is constant on a large fraction of the set. First
we find such a coordinate on one side of a complete bipartite graph
(Lemma~\ref{lem:labels}). We then show how to choose the graph so
that this value is frequent in the whole set.

\subsection{Complete bipartite graphs on lines}\label{sub:trace}

For the proof of Proposition~\ref{prop:H} we need a supply of
complete bipartite graphs in $H$. We find them on lines and use
the same description of the edges to check the degree, connectivity
and odd girth of $H$ needed in Sections~\ref{sec:proof} and~\ref{sec:odd}.

We work in dimension $r$, taking $r=4$ for triangles and $r=2k$
for longer odd cycles. Let $Y=\F_Q^r$, where $Q=q^h$, $q\ge m^{48}$
is a power of a prime $p$ and $2\le r<p\le m$. Keep $W$ and $A$ as
in Section~\ref{sec:group}. Let $H=\Cay(Y,S)$, where $S$ is given
by~\eqref{eq:seed} with $(\tau,\tau^2,\tau^3,\tau^4)$ replaced by
$v_\tau=(\tau,\tau^2,\ldots,\tau^r)$. This gives a higher-dimensional
variant of Kopparty's triangle-free graph~\cite{Kopparty}.
For the trace condition, see also Bishnoi~\cite{Bishnoi} and Liu,
Mubayi and Munh\'a Correia~\cite{LMC}.

Fix $y\in Y$ and $\tau\in\F_Q^\times$. On the line $y+\F_Q v_\tau$
we group the vertices $y+zv_\tau$ according to $\Tr(z)$.
Write $C_i(y,\tau)=\{y+zv_\tau:z\in\F_Q,\ \Tr(z)=i\}$ for $i\in\F_p$.
In Section~\ref{sub:sampling} we use the fact that
\[
            H[C_0(y,\tau)\cup C_1(y,\tau)]\cong K_{Q/p,Q/p}.
\]
Indeed, the absolute trace is $\F_p$-linear and takes values in
$\F_p$ since $\Tr(z)^p=\Tr(z)$. It is onto since its defining
polynomial is nonzero of degree less than $Q$. Thus each class
has size $Q/p$. A nonzero difference $zv_\tau$ determines $\tau$
by the ratio of its second coordinate to its first. Hence two vertices
on the line are adjacent precisely when their class indices differ
by $1$ or $-1$. The line therefore induces a blow-up of $C_p$.
Counting the two neighboring classes in each direction gives
$\Delta(H)=|S|=2Q(Q-1)/p$.

To rule out short odd cycles using several directions, observe that
any $d\le r$ distinct vectors $v_\tau$ are linearly independent over
$\F_Q$. Indeed, the determinant on the first $d$ coordinates is a
Vandermonde determinant times the product of the $d$ nonzero
parameters. Thus, in any vanishing sum of at most $r$ elements
of $S$, the coefficients $z$ sum to zero separately for each $\tau$.
Taking traces, we obtain a sum of at most $r$ signs that vanishes
modulo $p$. Since $p>r$, it vanishes over the integers. Thus the
two signs occur equally often, and every closed walk of length at
most $r$ has even length.

Finally, the elements of trace one span $\F_Q$ over $\F_p$, since their
differences fill the kernel of the trace. Thus the additive subgroup
generated by $S$ contains every line $\F_Q v_\tau$. Taking $r$
distinct parameters gives a basis of $Y$ over $\F_Q$, so these lines
sum to $Y$. Hence $H$ is connected.

\subsection{Labelings of complete bipartite graphs}\label{sub:labels}

Suppose a complete bipartite graph has an admissible labeling in
$s$ coordinates, where $1\le s\le m$. Lemma~\ref{lem:labels} gives
a coordinate constant on at least a $q^{-4m}$ fraction of one side.
The link with Lemma~\ref{lem:forms} comes from a $4$-cycle. On each edge some coordinate gives a difference
$d\notin A$, so $B(d,d)=0$. If the same coordinate works on all four
edges, the alternating sum of these equations makes the differences
on the two sides orthogonal under every form.

\begin{lemma}\label{lem:labels}
Let $1\le s\le m$, and let $f:X\to W^s$ and $g:X'\to W^s$ be maps on
nonempty finite sets. Suppose that for every $x\in X$ and $x'\in X'$,
some coordinate of $f(x)-g(x')$ lies outside $A$. Then some coordinate
of $f$ or $g$ is constant on at least a $q^{-4m}$ fraction of its domain.
\end{lemma}

\begin{proof}
Choose $x\in X$ and $x'\in X'$ independently and uniformly. For each
pair at least one coordinate of the label difference lies outside
$A$. Thus for some $i_0\in[s]$, the random variables $w=f_{i_0}(x)$ and
$v=g_{i_0}(x')$ satisfy $\Pr(w-v\notin A)\ge 1/s\ge 1/m$.
Suppose the conclusion fails. Each point has probability less than
$q^{-4m}$ under either distribution. Thus every affine subspace of
$W$ of dimension at most $3m$ has probability at most $q^{-m}$.

To obtain a $3m$-dimensional space of differences on the first
side, take independent copies $w_0,\ldots,w_{3m}$ of $w$, also
independent of $v$. We estimate the probability that all these
values work with the same $v$. Conditioning on $v$ and using
convexity gives
\[
 \Pr(w_i-v\notin A\text{ for every }i)
 =\E_v\bigl[\Pr_w(w-v\notin A)^{3m+1}\bigr]\ge m^{-(3m+1)}.
\]
For an upper bound, expose the $w_i$ in order. With probability
at most $3mq^{-m}$ they are affinely dependent, since each new point
falls in the affine span of its predecessors with probability at most
$q^{-m}$.

Now fix affinely independent $w_0,\ldots,w_{3m}$. For any two
values $v,v'$ satisfying the event, we have
$B(w_i-v,w_i-v)=B(w_i-v',w_i-v')=0$ for every $i$. Subtracting
these two identities and then subtracting the corresponding
identity for $i=0$ gives
\[
    2B(w_i-w_0,v-v')=0.
\]
The vectors $w_i-w_0$ span a space of dimension $3m$. Since $p$ is
odd, Lemma~\ref{lem:forms} implies that the differences $v-v'$ span
a space of dimension less than $3m$. Hence all possible $v$ lie in
an affine subspace of probability at most $q^{-m}$. Including the
case of affine dependence gives an upper bound of
$(3m+1)q^{-m}<m^{-(3m+1)}$, a contradiction.
\end{proof}

\subsection{From two trace classes to the whole set}\label{sub:sampling}

Lemma~\ref{lem:labels} gives a frequent coordinate value on one
side of a complete bipartite graph. To prove Proposition~\ref{prop:H},
we need such a value on the whole labeled set $X$. For sufficiently
large $X$, we find two consecutive trace classes meeting $X$ such
that any coordinate value occurring on at least a $q^{-4m}$ fraction
of either intersection occurs on at least a $q^{-10m}$ fraction of $X$.

Choose $\tau\in\F_Q^\times$ and $y\in Y$ independently and uniformly.
Write $U_\tau=\{zv_\tau:\Tr(z)=0\}$ and fix $\eta\in\F_Q$ of trace one.
The two classes from Section~\ref{sub:trace} are cosets of the
$\F_p$-subspace $U_\tau$,
\[
    C=C_0(y,\tau)=y+U_\tau,\qquad
    C'=C_1(y,\tau)=y+\eta v_\tau+U_\tau.
\]
They have the same distribution since $y+\eta v_\tau$ is uniform
for fixed $\tau$.

For $X\subseteq Y$, let $\mu_X=\E|X\cap C|$. We will apply the next
estimate to $X$ and to each subset on which one label coordinate
takes a prescribed value. The linear dependence of the variance bound
on $\mu_X$ will allow us to sum over these subsets.

\begin{lemma}\label{lem:variance}
For every $X\subseteq Y$ we have
\[
  \mu_X=\frac{|X|}{pQ^{r-1}},
  \qquad
  \Var |X\cap C|\le 2r\mu_X.
\]
\end{lemma}

\begin{proof}
For fixed $\tau$, the probability that a given point lies in $C$
is $|U_\tau|/|Y|=1/(pQ^{r-1})$, giving the expectation. For the variance
we expand the intersection size in additive characters. Averaging
over $y$ separates the contributions of different characters, and
averaging over $\tau$ will bound each contribution by counting roots
of a polynomial.

Write $e(c)=\exp(2\pi\mathrm{i}c/p)$ for $c\in\F_p$, viewed modulo
$p$, and put $\chi_b(x)=e(\Tr(b\cdot x))$ for $b,x\in Y$. By surjectivity
of the trace, $\Tr(b\cdot x)$ is uniform in $\F_p$ for uniform $b$
whenever $x\ne0$. Thus
$\sum_{b\in Y}\chi_b(x)=|Y|\mathbf 1_{\{0\}}(x)$.
We also have
\[
 \sum_{u\in U_\tau}\chi_b(u)
 =\frac1p\sum_{c\in\F_p}\sum_{z\in\F_Q}
     e\bigl(\Tr((b\cdot v_\tau-c)z)\bigr)
 =\frac Qp\,\mathbf 1_{\F_p}(b\cdot v_\tau).
\]
Indeed, averaging over $c$ selects the $z$ with $\Tr(z)=0$,
whereas summing first over $z$ gives zero unless $b\cdot v_\tau=c$.

Expanding the condition $y+u=x$ by the first identity and summing
over $u$ by the second gives
\[
 |X\cap C|
 =\sum_{x\in X}\sum_{u\in U_\tau}\mathbf 1_{\{0\}}(y+u-x)
 =\frac{Q/p}{|Y|}\sum_{b:\,b\cdot v_\tau\in\F_p}
     \chi_b(y)\sum_{x\in X}\chi_b(-x).
\]
The term $b=0$ is $\mu_X$. Subtract it and square the absolute value.
Averaging over $y$ removes all cross terms since
$\E_y\chi_b(y)\overline{\chi_{b'}(y)}=0$ for $b\ne b'$.
Averaging over $\tau$ now gives
\[
 \Var |X\cap C|
 =\left(\frac{Q/p}{|Y|}\right)^2
 \sum_{b\ne0}\left|\sum_{x\in X}\chi_b(-x)\right|^2
      \Pr_\tau(b\cdot v_\tau\in\F_p).
\]
For $b\ne0$, $b\cdot v_\tau$ is a nonconstant polynomial in $\tau$
of degree at most $r$, so this probability is at most $rp/(Q-1)$.
By the same orthogonality identity,
\[
 \sum_{b\in Y}\left|\sum_{x\in X}\chi_b(-x)\right|^2
 =\sum_{x,x'\in X}\sum_{b\in Y}\chi_b(x'-x)=|Y||X|.
\]
Substitution gives $rQ\mu_X/(Q-1)\le2r\mu_X$ as an upper bound.
\end{proof}

We now prove the bound on $\beta_m(H)$ by induction on the number of label coordinates.

\begin{proposition}\label{prop:H}
For $0\le s\le m$ we have $\beta_s(H)\le q^{1+10ms}Q^{r-1}$.
\end{proposition}

\begin{proof}
Suppose $X\subseteq Y$ has an
admissible labeling $f:X\to W^s$ and
$|X|>q^{1+10ms}Q^{r-1}$. Then $\mu_X>q^{1+10ms}/p$. By
Lemma~\ref{lem:variance} and Chebyshev's inequality,
\[
 \Pr\bigl(|X\cap C|<\mu_X/2\bigr)\le 8r/\mu_X.
\]
The same holds for $C'$. When $s=0$, we have $16r/\mu_X<1$, so
we can choose both cosets to meet $X$. This gives an edge in $H[X]$,
contrary to independence.

Let $s\ge1$. For $i\in[s]$ and $d\in W$ put
$X_{i,d}=\{x\in X:f_i(x)=d\}$. By~\eqref{eq:class} and induction,
\[
 |X_{i,d}|\le\beta_{s-1}(H)
 \le q^{1+10m(s-1)}Q^{r-1}<q^{-10m}|X|.
\]
We want each class to occupy less than a $q^{-4m}$ fraction of
$X\cap C$. When $|X\cap C|\ge\mu_X/2$, it suffices to keep
$|X_{i,d}\cap C|$ below $q^{-4m}\mu_X/2$. Its mean is less than
$q^{-10m}\mu_X$, hence less than half this threshold.

For each $i$ the classes partition $X$, so
$\sum_{i,d}\mu_{X_{i,d}}=s\mu_X$. This is where the linear dependence
on the mean in Lemma~\ref{lem:variance} is useful. By Chebyshev's
inequality and the union bound,
\[
 \Pr\left(\max_{i,d}|X_{i,d}\cap C|\ge q^{-4m}\mu_X/2\right)
 \le\sum_{i,d}\frac{2r\mu_{X_{i,d}}}{(q^{-4m}\mu_X/4)^2}
 =\frac{32rsq^{8m}}{\mu_X}.
\]
Applying both estimates to $C$ and $C'$ gives a total failure
probability of at most
\[
 \frac{16r+64rsq^{8m}}{\mu_X}<\frac{(16r+64rm)p}{q}<1,
\]
since $1\le s\le m$, $r<p\le m$ and $q\ge m^{48}$.
We can therefore choose $C,C'$ so that $X\cap C$ and $X\cap C'$
are nonempty and on each side every class $X_{i,d}$ occupies less
than a $q^{-4m}$ fraction. All edges between the sides are present,
contradicting Lemma~\ref{lem:labels}.
\end{proof}

\section{Linear maps for the projection estimate}\label{sec:maps}

We now verify the projection hypothesis~\eqref{eq:average} of
Proposition~\ref{prop:extension} for the triangle-free construction.
By~\eqref{eq:gamma} and Proposition~\ref{prop:H} with $r=4$ and $s=m$,
\[
 |\Gamma|\beta_m(H)\le q^{2m^2+6m+1+10m^2}Q^3
 \le q^{14m^2}Q^3\le Q^{7/2},
\]
since $h\ge64m^2$. Thus it suffices to find linear maps $L_a:W\to Y$
such that every $E\subseteq W\times Y$ of size at most $Q^{7/2}$ has
at least $|E|/2$ distinct images under $(d,y)\mapsto y+L_a d$ on
average over $a$. We use the same maps at all $m$ stages.

Lemma~\ref{lem:maps} gives such maps for sets of size at most
$\rho^b$, where $b=\dim_{\F_q}Y$ and $\rho=q/m^6$. For triangles
$b=4h$ and $q=m^{48}$, so $\rho^b=Q^{7/2}$. In
Section~\ref{sub:oddbounds} we use the lemma with $b=2kh$.

\begin{lemma}\label{lem:maps}
Let $m>1$ and $q\ge m^{48}$ be powers of the same prime $p$.
Let $W=\F_q^{m^2}$ and let $Y$ be a $b$-dimensional
vector space over $\F_q$, where $b\ge1$. Let $D$ be the least power
of two at least $b+m^2$ and suppose $2Db\le m^6$.
Put $\rho=q/m^6$. There are $\F_q$-linear maps $L_a:W\to Y$,
$a\in\F_q$, such that for every $E\subseteq W\times Y$ with $|E|\le\rho^b$,
\[
   \frac1q\sum_{a\in\F_q}|\{y+L_a d:(d,y)\in E\}|\ge |E|/2.
\]
Given the field representation, a basis of $Y$
and an irreducible polynomial of degree $D$ over $\F_q$, the maps
can be constructed deterministically in $(qm)^{O(1)}$ bit operations.
\end{lemma}

\begin{proof}
We first construct linear maps $P_a$ satisfying the averaging
estimate (Claim~\ref{cl:loss}). We then choose a common copy of $Y$
in their domain (Claim~\ref{cl:subspace}). This will allow us to put
all the maps in the form $(d,y)\mapsto y+L_a d$ without decreasing
the number of distinct images. For the first part we use the
construction of Guruswami, Umans and Vadhan~\cite{GUV} with
Frobenius powers as in Cheraghchi~\cite[Corollary~2.23]{Cher}
and Cheraghchi and Indyk~\cite{CI}.

Identify $Y$ with $\F_q^b$ via the given basis and $\F_q^{b+m^2}$
with the polynomials of degree less than $b+m^2$. Write $g$ for
the given irreducible polynomial. In our application we use the
polynomial basis of $\F_Q$ over $\F_q$ in each coordinate of $Y$.
The fields and $g$ are specified in
\hyperlink{order-fields}{Step~3 of Section~\ref*{sec:proof}}.

For an input polynomial $f$ and $0\le i<b$, let $f_i$ be the
remainder of $f^{\rho^i}$ on division by $g$. These $b$ polynomials
have degree less than $D$, yet their products modulo $g$ recover
every power $f^j$ with $0\le j<\rho^b$ by writing $j$ in base $\rho$.

Since $\rho$ is a power of $p$, the map $\varphi(c)=c^\rho$ is
an automorphism of $\F_q$. Write $\varphi^{-i}$ for the $i$-fold
iterate of its inverse.
For each $a\in\F_q$ define $P_a:\F_q^{b+m^2}\to\F_q^b$ by
\[
 P_a(f)=\bigl(\varphi^{-i}(f_i(a))\bigr)_{0\le i<b}.
\]
The map $f\mapsto f_i$ is additive, and multiplying $f$ by $c\in\F_q$
multiplies $f_i$ by $\varphi^i(c)$. Applying $\varphi^{-i}$ restores
the scalar $c$, so $P_a$ is $\F_q$-linear.

Each image with $r$ preimages accounts for a loss of $r-1$ when
we count distinct images under $P_a$. We will turn this loss into
$r-1$ factors of $X-a$ in a determinant, as in Lemma~\ref{lem:forms}.

\begin{claim}\label{cl:loss}
For every $\mathcal F\subseteq\F_q^{b+m^2}$ of size $N\le\rho^b$,
we have 
\(
 \sum_{a\in\F_q}\bigl(N-|P_a(\mathcal F)|\bigr)\le NDb\rho.
\)
\end{claim}

\begin{claimproof}
Assume $N\ge1$. We construct a matrix $\mathcal M$ with one
column for each $f\in\mathcal F$. For row $0\le j<N$, write
$j=\sum_{i=0}^{b-1}j_i\rho^i$ with $0\le j_i<\rho$ and put
\[
 \mathcal M_{j,f}=\prod_{i:\,j_i>0} f_i(X)^{j_i}
 \equiv\prod_{i:\,j_i>0}(f^{\rho^i})^{j_i}=f^j\pmod g .
\]
Each entry has degree less than $Db\rho$. Since the inputs have
degree less than $D$, they remain distinct in $\F_q[X]/(g)$.
Thus $\mathcal M$ reduces to a Vandermonde matrix modulo $g$, so
$\det\mathcal M$ is nonzero and has degree at most $NDb\rho$.

Fix $a\in\F_q$. Inputs with the same image under $P_a$ have the
same values $f_i(a)$ for all $i$. In each such class subtract one
column from the others. This gives $N-|P_a(\mathcal F)|$ columns
divisible by $X-a$, so $(X-a)^{N-|P_a(\mathcal F)|}$ divides
$\det\mathcal M$. Summing over $a$ proves the claim.
\end{claimproof}

For $|\mathcal F|=N\le\rho^b$, Claim~\ref{cl:loss} and $2Db\le m^6$ give
\begin{equation}\label{eq:poly}
  \frac1q\sum_{a\in\F_q}|P_a(\mathcal F)|
  \ge N\left(1-\frac{Db\rho}{q}\right)
  =N\left(1-\frac{Db}{m^6}\right)\ge N/2.
\end{equation}

To put the projections in the required form, we seek an isomorphism
$T:W\oplus Y\to\F_q^{b+m^2}$ such that $P_aT(d,y)=A_a(y+L_a d)$
for linear maps $A_a:Y\to Y$. Then $y+L_a d$ has at least as many
distinct values as $P_aT(d,y)$. Taking $d=0$ shows that $P_a$ must
map the chosen copy of $Y$ onto its full image. We need the same
copy for every $a$, since~\eqref{eq:poly} averages over a fixed set.

\begin{claim}\label{cl:subspace}
There is a $b$-dimensional subspace $U\subseteq\F_q^{b+m^2}$ such
that $P_a(U)=\im P_a$ for every $a\in\F_q$.
\end{claim}

\begin{claimproof}
Start with $U=\{0\}$. For each $a$ with $P_a(U)\ne\im P_a$,
the vectors that fail to enlarge $P_a(U)$ form the proper subspace
$P_a^{-1}(P_a(U))$. Adjoining a vector outside the union of these
subspaces increases the dimension of every such image by one. As
each image has dimension at most $b$, at most $b$ steps suffice.
If the equalities hold earlier, extend $U$ to dimension $b$
by adjoining, at each step, the first standard basis vector outside $U$.

To find a vector outside all the proper subspaces, consider them in
turn. There are at most $q$ of them. Keep a vector $v$ outside the
subspaces already considered, starting with a basis vector outside the
first one. If $v$ lies in the next subspace, take a basis vector $w$
outside it. All $q$ vectors
\[
      w,\qquad v+\lambda w\quad(\lambda\in\F_q^\times)
\]
avoid this subspace. Each earlier subspace contains at most one of them,
since the span of any two contains $v$. As there are at most $q-1$
earlier subspaces, at least one choice avoids them all.
\end{claimproof}

Extend the ordered basis of $U$ from Claim~\ref{cl:subspace} by
adjoining standard basis vectors in order whenever they increase the
span. Let $T$ send the given basis of $Y$ to the basis of $U$ and the
standard basis of $W$ to the added vectors, in order. Write
$P_aT(d,y)=F_a d+A_a y$ with $F_a:W\to Y$ and $A_a:Y\to Y$ linear.
Since $\im F_a\subseteq\im P_a=P_a(U)=\im A_a$, we can solve for
$L_a$ one column at a time in the equation
\begin{equation}\label{eq:solve}
 A_aL_a=F_a .
\end{equation}
Thus $P_aT(d,y)=A_a(y+L_a d)$, and for $|E|\le\rho^b$ we have
\[
 \frac1q\sum_a|\{y+L_a d:(d,y)\in E\}|
 \ge\frac1q\sum_a|P_a(T(E))|\ge |E|/2
\]
by~\eqref{eq:poly} applied to $\mathcal F=T(E)$.

Only the proof uses the large matrix $\mathcal M$.
To construct the maps we evaluate each $P_a$ on the standard basis,
using repeated squaring for
$f_{i+1}=f_i^\rho\bmod g$ and tabulating $\varphi^{-1}$ on $\F_q$.
Claim~\ref{cl:subspace} uses at most $b$ rounds, each handling at most
$q$ subspaces. For each we test at most $b+m^2$ basis vectors and
$q$ further candidates against at most $q$ subspaces. These tests
and~\eqref{eq:solve} use linear algebra in dimension $b+m^2$.
Since $b\le D\le m^6$ and $\rho\le q$, the total cost is
$(qm)^{O(1)}$ bit operations in the polynomial representation of
$\F_q$ over its prime field.
\end{proof}

\section{Completing the proof for triangles}\label{sec:proof}

We first prove Proposition~\ref{prop:direct} for the final graph
$H_m$ of the recursion in Definition~\ref{def:recursive}. To obtain
the graph of prescribed order $n$ in Theorem~\ref{thm:graph}, we
may stop at an earlier stage. For fixed $m$ the orders of the
$H_j$ form a geometric progression with ratio $|\Gamma|$, so at
most $|\Gamma|$ copies of a suitable $H_j$ suffice. We use the
explicit rule of Definition~\ref{def:direct} to test adjacency.

\begin{proof}[Proof of Proposition~\ref{prop:direct} and Theorem~\ref{thm:graph} for $k=2$]
We now prove the triangle case in the following four steps.
In the first two steps, we collect the required graph-theoretic
properties of the graphs defined in Section~\ref{sec:outline}. In the last two steps, we establish strong explicitness.
\begin{itemize}
 \setlength{\itemsep}{2pt}
 \setlength{\parsep}{0pt}
 \item \hyperlink{order-bounds}{\emph{Step~1.}} We verify triangle-freeness and connectivity
       and bound the degree and independence number of each $H_j$.
 \item \hyperlink{order-size}{\emph{Step~2.}} We obtain a graph on $[n]$
       from at most $|\Gamma|$ copies of a suitable $H_j$.
 \item \hyperlink{order-fields}{\emph{Step~3.}} We reconstruct the fields,
       bilinear forms and linear maps from $n$ alone.
 \item \hyperlink{order-query}{\emph{Step~4.}} We test adjacency by
       recovering the corrections in~\eqref{eq:direct} from the given pair.
\end{itemize}

\hypertarget{order-bounds}{}\noindent\textbf{Step 1.}
We verify the hypotheses of Proposition~\ref{prop:extension}
with $\ell_0=3$. By Lemma~\ref{lem:group},~\eqref{eq:cancel}
holds and the sets $\sigma_a(A)$ generate $\Gamma$.
For $b=4h$ we have $D=O(m^2)$, so $2Db\le m^6$ for large $m$.
Thus Lemma~\ref{lem:maps} applies and gives~\eqref{eq:average}
by the calculation at the start of Section~\ref{sec:maps}.
Since $H$ is connected and triangle-free by Section~\ref{sub:trace},
so is each $H_j$.

For every positive power $m$ of $p$ and $0\le j\le m$ put
\[
 N_j(m)=|\Gamma|^j Q^4=q^{j(2m^2+6m)+4h}.
\]
This is the order of $H_j$ whenever $m$ is sufficiently large. Since $qM\le\sqrt{|\Gamma|}$
and $|S|\le Q^2$, Proposition~\ref{prop:extension} gives
\[
 \Delta(H_j)\le\sqrt{N_j(m)},\qquad
 \frac{\alpha(H_j)}{N_j(m)}
 \le\left(\frac2M\right)^j\frac{\beta_m(H)}{Q^4}
 \le\left(\frac2M\right)^j .
\]
For $j=m$ this proves Proposition~\ref{prop:direct}, since
$\log_q N_m(m)=2m^3+O(m^2)$.

\medskip

\hypertarget{order-size}{}\noindent\textbf{Step 2.}
We first choose $m$ to fix the parameters of the construction and
then choose the stage $j$ at which to stop. Let $m$ be the
least element of $\{p,p^2,\ldots\}$ with $N_m(m)\ge n$.
For large $n$ we have $N_{m/p}(m/p)<n\le N_m(m)$, so Step~1 gives
\[
 \log n=\Theta(m^3\log m),\qquad
 m^2\log m=O\bigl((\log n)^{2/3}(\log\log n)^{1/3}\bigr).
\]
Since $\log N_0(m)=O(m^2\log m)=o(\log n)$, we may choose the
largest $j\le m$ with $N_j(m)\le n$. If $j=m$ we have equality.
Otherwise $n<N_{j+1}(m)=|\Gamma|N_j(m)$, so in either case
$\lceil n/N_j(m)\rceil\le|\Gamma|$.

Take $\lceil n/N_j(m)\rceil$ disjoint copies of $H_j$. Order the
vertices lexicographically within each copy as in Step~3 and let
$G$ be the graph induced by the first $n$ vertices, one copy at a time.
Then $G$ is triangle-free and $\Delta(G)\le\sqrt{N_j(m)}\le\sqrt n$.
We bound an independent set in each copy using Step~1 and record
the resulting integer bound for Theorem~\ref{thm:ramsey}.
\begin{equation}\label{eq:integer}
 \alpha(G)\le \Phi_2(n):=
 \left\lceil\frac{n}{N_j(m)}\right\rceil N_j(m)
 \left(\frac2M\right)^j .
\end{equation}
Since $\sqrt{N_j(m)}(2/M)^j=2^j q^{3mj}Q^2$ and $j\le m$, we obtain
\[
 \Phi_2(n)\le\sqrt n\,|\Gamma|\,2^j q^{3mj}Q^2
 \le\sqrt n\exp\!\left(
 O\bigl((\log n)^{2/3}(\log\log n)^{1/3}\bigr)\right),
\]
where $h<128m^2$. The orders $N_m(m)$ increase strictly with $m$.
For $n=N_m(m)$ we therefore obtain $H_m$ itself, a connected Cayley
graph of the group $\Gamma^m\times Y$ of nilpotency class two.

To define the algorithm for every $n$, take the edgeless graph on
$[n]$ and set $\Phi_2(n)=n$ if $n<N_0(m)$ or $2Db>m^6$. This affects
only finitely many orders. Otherwise $j$ exists and $2Db\le m^6$ with $D\ge b\ge256m^2$
implies $m>256$, sufficient for the estimates in
Sections~\ref{sec:group}--\ref{sec:maps}.

\medskip

\hypertarget{order-fields}{}\noindent\textbf{Step 3.}
We show how to recover the parameters, fields and maps from $n$
alone. Since $q=m^{48}$ and $\log n=\Theta(m^3\log m)$, it suffices
to use $(qm)^{O(1)}$ bit operations. We find $m$ in $O(\log m)$ trials,
check the exceptional cases in Step~2 and, if neither occurs, find
$j$ by comparing the orders $N_j(m)$ with $n$. These calculations
and the evaluation of $\Phi_2(n)$ use integers of $O(\log n)$ bits.

For fixed $m$ we use the same fields and maps for every $j$.
Represent $\F_p$ by $0,\ldots,p-1$ and list polynomial coefficients
in increasing order of degree. Use the induced lexicographic order on
field elements and vectors. We enumerate the indices $a$ in
Claim~\ref{cl:subspace} in field order. We choose the first successful
candidate in each search, using the standard basis in order, and
solve linear systems using left-to-right pivots and setting all
free variables to zero.

To construct $\F_q$, we test monic polynomials of degree
$48\log_p m$ over $\F_p$ for irreducibility by trial division
up to half this degree. There are $q=m^{48}$ candidates and
fewer than $q$ monic trial divisors of positive degree. We find
the element $\gamma$ of Lemma~\ref{lem:forms} by testing the first
$24m^2$ positive powers of each nonzero element.

For degrees $h$ and $D$ we avoid exhaustive search by using the
fact that both are powers of two. We find a nonsquare
$\theta\in\F_q^\times$ by enumeration and take
\[
 \F_Q=\F_q[X]/(X^h-\theta),\qquad g=X^D-\theta.
\]
Indeed, $X^{2^i}-\theta$ is irreducible over $\F_q$ for every $i\ge1$.
To see this, start with $\theta$ and successively adjoin square roots.
In a field of order $s\equiv1\pmod4$, adjoining a square root $\omega$
of a nonsquare $c$ doubles the degree, and $\omega$ is again a nonsquare
since
\[
 \omega^{(s^2-1)/2}
 =\bigl(c^{(s-1)/2}\bigr)^{(s+1)/2}=-1.
\]
This applies at every step since $q$ is an odd square. The last root
generates the whole tower by successive squaring, so after $i$ steps
it has degree $2^i$ over $\F_q$.

Both degrees are $O(m^2)$, so field elements use $O(m^2\log m)$
bits and arithmetic, including inversion by the extended Euclidean
algorithm, takes $m^{O(1)}$ bit operations. In the same time we can
evaluate the trace by its formula in
Section~\ref{sub:construction}, the forms $B_\nu$ by~\eqref{eq:forms}
and the maps $L_a$ by Lemma~\ref{lem:maps}.

\medskip

\hypertarget{order-query}{}\noindent\textbf{Step 4.}
The two vertices determine all nonzero differences and their types
in~\eqref{eq:direct}. We recover them directly, avoiding a search
over $q^j$ choices of types.

Subtract one from each vertex index and divide by
$N_j(m)$. If the quotients differ, the vertices lie in different
copies and are nonadjacent. Otherwise write the remainders in base
$p$, padding with leading zeros to the common length $\log_p N_j(m)$.
Reading the digits in the order fixed in Step~3 recovers the $j$
triples and the $Y$-coordinate of each vertex of $H_j$. The same
test works in the last copy since we took an induced subgraph.

For each $i\in[j]$ put $d_i=u_i'-u_i$ and check that $d_i\in A$.
If $d_i\ne0$, let $s$ be the first position with $(d_i)_s\ne0$.
The second coordinate forces
\[
       a_i=\frac{(v_i'-v_i)_s}{(d_i)_s}.
\]
If $d_i=0$, take $a_i=0$, since then $L_{a_i}d_i=0$ for every type.
Check both $v_i'-v_i=a_id_i$ and $z_i'-z_i=B(a_i u_i-v_i,d_i)$.
If any check fails, the two vertices are nonadjacent.

The difference remaining after the $j$ projections is
$\xi=y'-y+\sum_{i=1}^j L_{a_i}d_i$. By~\eqref{eq:direct}, the
vertices are adjacent precisely when $\xi\in S$.
This requires $\xi_1\ne0$ and $\tau=\xi_2/\xi_1\ne0$.
We then check that $\xi=(\xi_1/\tau)v_\tau$ and
$\Tr(\xi_1/\tau)\in\{1,-1\}$. Since $j\le m$, the total time
for the given pair, including all computations in Step~3, is
$m^{O(1)}=(\log n)^{O(1)}$ bit operations.
\end{proof}

\section{General odd cycles}\label{sec:odd}

For $k\ge3$ we use the same recursion, but need cancellation for
walks of length at most $2k-1$. We enlarge the group so that any
failure of cancellation would already occur in three steps
(Lemma~\ref{lem:oddgroup}). The independence bound follows as for triangles.

\subsection{The construction}\label{sub:oddconstruction}

Each stage of the recursion contributes a factor $2/M$ to the bound on
the independence ratio. For the exponent $1-1/k$ we want
$2/M=|\Gamma|^{-1/k+o(1)}$. Thus in~\eqref{eq:oddstep} we replace
the pair $(u,v)$ of~\eqref{eq:direct} by a vector in $W^k$.

Let $p$ be the least prime greater than $2k$, let $m$ be a sufficiently
large power of $p$ and let $h$ be the least power of two at least
$32km^2$. Take
\[
 q=m^{24k},\quad Q=q^h,\quad W=\F_q^{m^2},\quad M=|W|,\quad
 Z=\F_q^{6m},\quad Y=\F_Q^{2k}.
\]
Use the same $B:W\times W\to Z$ and $A$ as in Section~\ref{sec:group}
with these parameters. Take the graph $H=\Cay(Y,S)$ of
Section~\ref{sub:trace} with $r=2k$ and the linear maps $L_a$
of Lemma~\ref{lem:maps} with $b=2kh$.

Write $x=(x_0,\ldots,x_{k-1})\in W^k$. To retain the group law
of Section~\ref{sub:group} on every pair of coordinates, use one
copy of $Z$ for each pair of positions. Thus
\[
 \Gamma=W^k\times Z^{\binom{k}{2}},\qquad
 \Omega(x,x')_{rs}=B(x_r,x'_s)-B(x_s,x'_r)
       \quad(0\le r<s<k).
\]
The product~\eqref{eq:law} again gives a group of nilpotency class two.
Put
\[
 T_a d=(d,ad,\ldots,a^{k-1}d),\qquad
 \sigma_a(d)=(T_a d,0),\qquad \pi(x,z)=x_0 .
\]
Since $\Omega(T_a d,T_a d')=0$ and the first coordinates add,
$\sigma_a$ and $\pi$ are homomorphisms.

Starting with $H_0=H$, apply the recursion of
Section~\ref{sub:extension} with this group and these maps.
The explicit rule~\eqref{eq:step} now takes the following form.
To obtain the neighbors of $((x_i,z_i)_{i=1}^j,y)$ in $H_j$, choose
$a_i\in\F_q$, $d_i\in A$ and $\xi\in S$ and set
\begin{equation}\label{eq:oddstep}
 \begin{aligned}
 (x_i',z_i')&=\bigl(x_i+T_{a_i}d_i,\,z_i+\Omega(x_i,T_{a_i}d_i)\bigr)
                    \qquad(i\in[j]),\\[2pt]
 y'&=y+\xi-\sum_{i=1}^j L_{a_i}d_i .
 \end{aligned}
\end{equation}

For any set of at most $k$ types, the subspaces $T_a(W)$ form a
direct sum by the Vandermonde determinant. Thus, as in
Section~\ref{sub:cycles}, a single linear map $L:W^k\to Y$ can satisfy
$LT_a=L_a$ for all these types.

\subsection{Reducing a short closed walk to three steps}\label{sub:compression}

For at most $k$ types, the direct sum property gives~\eqref{eq:cancel}.
With more types in at most $2k-1$ steps, some type occurs only once.
We project to the group of Section~\ref{sub:group} so that the steps
on each side of this occurrence combine into a single step.

\begin{lemma}\label{lem:oddgroup}
The maps $\sigma_a$ satisfy~\eqref{eq:cancel} for $\ell_0=2k-1$,
and the sets $\sigma_a(A)$ together generate $\Gamma$.
\end{lemma}

\begin{proof}
Suppose that a product of at most $2k-1$ factors $\sigma_{a_i}(d_i)$
with $d_i\in A$ is the identity. Discard all factors with $d_i=0$.
If at most $k$ types remain, the direct sum property above gives
\eqref{eq:cancel} from $\sum_i T_{a_i}d_i=0$.

Suppose that more than $k$ types remain. Some type occurs just once.
Since the length is at most $2k-1$, we can cyclically shift the
product so that this occurrence has at most $k-1$ factors on either
side. The product remains the identity under a cyclic shift.
Denote the new position by $b_0$ and put $d=d_{b_0}$.

We want the factors before, at and after $b_0$ to project to steps
of types $0$, $1$ and $2$, respectively. The powers of $a$ in
$T_a d$ make it possible to prescribe these projections using
polynomials. For polynomials $F,G$ of degree less than $k$, write
$f_r,g_r$ for their coefficients of $X^r$ and put
\[
 Ux=\left(\sum_{r=0}^{k-1}f_rx_r,\sum_{r=0}^{k-1}g_rx_r\right),
 \qquad Vz=\sum_{0\le r<s<k}(f_rg_s-f_sg_r)z_{rs}.
\]
Write $\Omega_2$ for the bilinear map on $W^2$ of Section~\ref{sub:group}.
Expanding both sides gives
$\Omega_2(Ux,Ux')=V\Omega(x,x')$.
By~\eqref{eq:law}, $(x,z)\mapsto(Ux,Vz)$ is therefore a homomorphism
to the group $W^2\times Z$ of Section~\ref{sub:group}. In particular,
the image of $\sigma_{a_i}(d_i)$ is $((F(a_i)d_i,G(a_i)d_i),0)$.

Choose polynomials $P,R$ of degree less than $k$ such that
\[
 P(a_{b_0})=R(a_{b_0})=1,\qquad
 P(a_i)=0\ (i<b_0),\qquad R(a_i)=0\ (i>b_0).
\]
For $P$ take the product of $X-a_i$ over $i<b_0$ and divide by its
value at $a_{b_0}$, which is nonzero since this type occurs only once.
Use the factors with $i>b_0$ for $R$.
Taking $F=P+R$ and $G=2P$ gives the desired types. Indeed,
$G=0$ at the types on the left, $G=F$ at the chosen type and
$G=2F$ at the types on the right. A type occurring on both sides
is a root of both polynomials, so its steps disappear. The projected
increments in $W^2$ are
\[
 \begin{cases}
 (R(a_i)d_i,0) & i<b_0,\\
 (2d,2d) & i=b_0,\\
 (P(a_i)d_i,2P(a_i)d_i) & i>b_0 .
 \end{cases}
\]
Within each outer block all steps have the same type, so their
increments add and the central coordinate stays zero. The three resulting
increments have the form $(x,0),(2d,2d),(y,2y)$. Their sum is zero,
so $x=y=-d$. Thus the projected product has increments
\[
 (-d,0),\qquad (2d,2d),\qquad (-d,-2d).
\]
By~\eqref{eq:triangle} its central coordinate is $-2B(d,d)\ne0$,
since $d\in A\setminus\{0\}$. This contradicts the fact that the
projection is a homomorphism.

Finally $A-A=W$ by the proof of Lemma~\ref{lem:group}. Thus the
subgroup generated by the $\sigma_a(A)$ contains every $\sigma_a(W)$
and projects onto $W^k$ by the Vandermonde determinant.
For $r<s$, take lifts of vectors supported at $r$ and $s$ with
entries $x$ and $y$, respectively. Their commutator has $2B(x,y)$
in position $(r,s)$ and zero elsewhere. As in Lemma~\ref{lem:group},
these commutators generate each copy of $Z$.
\end{proof}

\subsection{Completing the proofs}\label{sub:oddbounds}

We verify~\eqref{eq:average} for the larger group and complete
Theorem~\ref{thm:graph} for $k\ge3$. For all $k\ge2$ we then use the
bound on $\alpha(G)$ to choose the order of $G_t$ in Theorem~\ref{thm:ramsey}.

\begin{proof}[Proof of Theorem~\ref{thm:graph} for $k\ge3$]
By Section~\ref{sub:oddconstruction}, $|\Gamma|=q^{km^2+6m\binom{k}{2}}$ and
$|\Gamma|^{1/k}=Mq^{3(k-1)m}\ge qM$.
The initial graph is connected and has odd girth at least $2k+1$
by Section~\ref{sub:trace}. To apply Proposition~\ref{prop:extension}
with $\ell_0=2k-1$, Lemma~\ref{lem:oddgroup} leaves only the projection
estimate to verify. By Proposition~\ref{prop:H} and the choice of $h$,
\[
 |\Gamma|\beta_m(H)
 \le q^{km^2+6m\binom{k}{2}+1+10m^2}Q^{2k-1}
 \le q^{(k+12)m^2}Q^{2k-1}\le Q^{2k-1/2}.
\]
In Lemma~\ref{lem:maps}, $b=2kh$, $D=O_k(m^2)$ and
$\rho=q/m^6=q^{1-1/(4k)}$. Thus $2Db\le m^6$ for large $m$ and
$\rho^b=Q^{2k-1/2}$, as required.

Consequently each $H_j$ is connected and has odd girth at least
$2k+1$. Writing $N_j(m)=|\Gamma|^j Q^{2k}$, we obtain as in
\hyperlink{order-bounds}{Step~1 of Section~\ref*{sec:proof}}
\[
 \Delta(H_j)\le N_j(m)^{1/k},\qquad
 \alpha(H_j)\le N_j(m)\left(\frac2M\right)^j
 =N_j(m)^{1-1/k}\,2^j q^{3(k-1)mj}Q^2 .
\]
Here $2^j q^{3(k-1)mj}Q^2=\exp(O_k(m^2\log m))$ since $j\le m$
and $h<64km^2$.

For prescribed $n$, choose $m$ and $j$ as in
\hyperlink{order-size}{Step~2}. Take $G$ to be the graph induced
by the first $n$ vertices of $\lceil n/N_j(m)\rceil$ disjoint copies
of $H_j$ and write $\Phi_k(n)$ for the bound in~\eqref{eq:integer}
with these parameters. Since
$\log_q N_m(m)=km^3+O_k(m^2)$, we again have
$\log n=\Theta_k(m^3\log m)$. As the number of copies is at most
$|\Gamma|=\exp(O_k(m^2\log m))$, we obtain $\Delta(G)\le n^{1/k}$ and
\[
 \alpha(G)\le\Phi_k(n)\le n^{1-1/k}
 \exp\!\left(O_k\bigl((\log n)^{2/3}(\log\log n)^{1/3}\bigr)\right).
\]
For $n=N_m(m)$ we again obtain $H_m$ itself. As before, if
$n<N_0(m)$ or $2Db>m^6$, we use the edgeless graph and set $\Phi_k(n)=n$.
Otherwise $2Db\le m^6$ and $D\ge b\ge64k^2m^2$ give $m>64k^2$, so
$6m\binom{k}{2}\le m^2$.

In \hyperlink{order-fields}{Step~3} use polynomials of degree
$24k\log_p m$ for $\F_q$ and order the pairs $(r,s)$ lexicographically.
The field construction applies since $q$ is an odd square.
In \hyperlink{order-query}{Step~4}, the first two coordinates of
$x_i'-x_i$ are $d_i$ and $a_i d_i$, so they determine $d_i$ and,
when $d_i\ne0$, $a_i$.
Take $a_i=0$ when $d_i=0$. Check $d_i\in A$ and all coordinates
in~\eqref{eq:oddstep}, testing the recovered $\xi$ for membership
in $S$ as before. Since $q=m^{24k}$ and $b,D=O_k(m^2)$, computing
$\Phi_k(n)$ and testing any given pair, including all preprocessing,
take $m^{O_k(1)}=(\log n)^{O_k(1)}$ bit operations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ramsey}]
\hypertarget{ramsey-proof}{}For all $k\ge2$ we use the integer bound
$\Phi_k(n)$ from the proof of Theorem~\ref{thm:graph} to choose the
order of $G_t$. By~\eqref{eq:integer},
$\Phi_k(n)\ge n/M^j\ge\sqrt n$ since $M^{2j}\le N_j(m)\le n$.
In the exceptional cases $\Phi_k(n)=n$.

Put $G_1=K_1$. For $t\ge2$, let $n_t$ be the largest power of two
with $\Phi_k(n_t)<t$. Such a power exists since $\Phi_k(1)=1$,
and $n_t<t^2$. Take $G_t$ to be the graph on $[n_t]$ constructed
above. Testing the $O(\log t)$ candidate orders with $\Phi_k$ and
deciding adjacency for any given pair take $(\log t)^{O_k(1)}$ bit
operations in total.

Every fixed power of two eventually passes the test, so $n_t\to\infty$.
By maximality,
\[
 t\le\Phi_k(2n_t)\le (2n_t)^{1-1/k}
 \exp\!\left(O_k\bigl((\log t)^{2/3}(\log\log t)^{1/3}\bigr)\right).
\]
Rearranging gives the claimed lower bound on $n_t$. Since $G_t$ has
odd girth at least $2k+1$ and $\alpha(G_t)<t$, we have
$r(C_{2k-1},K_t)>n_t$. Together with the upper bounds in
Section~\ref{sec:intro}, this gives the asserted Ramsey exponent.
\end{proof}

\paragraph{Declaration of AI use.}
The proof was obtained by GPT-6.3 Astra.

\phantomsection

\end{document}